\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\calS}{\mathcal S}
\newcommand{\lc}{\operatorname{lc}}
\newcommand{\ord}{\operatorname{ord}}
\allowdisplaybreaks
\begin{document}
\begin{center}
{\Large\bfseries Sharp bounds and return times for Laurent support\\[3pt]
in a polynomial parameter}
\par\medskip\normalsize Pengcheng Chen\par\smallskip 30 December 2026
\end{center}
\begin{abstract}
Let $U$ be a monic polynomial of degree $r\ge2$ whose root
multiplicities have greatest common divisor one. Expand
$Q\in\C[T]\setminus\C[U]$ at infinity in $Z=U(T)^{1/r}$.
Among the exponents outside $r\Z$ with nonzero coefficient,
the $(k+1)$st largest is at least $1-kr$. Equality identifies
the remaining exponents outside $r\Z$ with a translate of those
of the inverse $T(Z)$. Two equalities force eventual periodicity
of the support. A positive return of the inverse has least time
equal to the number of distinct finite critical values. We classify
all polynomials admitting such a return. The three families are
$(T-b)^r+c$ with $c\ne0$, scaled Chebyshev polynomials with
an affine change of variable, and $(T-b)^r+a(T-b)$ with $a\ne0$. For a returning inverse with at least
three finite critical values, the tree of local transpositions
for rotation-compatible radial loops is a star. In degree $r\ge3$
the possible least times are $1,2,r-1$. In degree two only time
one occurs.
\end{abstract}

\section{The bound and the return law}
Let $U\in\C[T]$ be monic of degree $r\ge2$. Assume that the gcd of
the multiplicities of its distinct roots is one. To make this
normalization for any nonconstant polynomial $P$, write
$P/\lc(P)=U^e$ with $e$ the gcd of its root multiplicities and $U$
monic. Then $(P/\lc(P))^{1/\deg P}=U^{1/r}$ with both formal roots
chosen to start with $T$. The degree $r$, the excluded exponents
and the condition $Q\notin\C[U]$ all refer to the normalized $U$.
When $r=1$ the whole polynomial ring is
$\C[U]$.

Write $Z=U(T)^{1/r}=T+O(1)$ and let $T=T(Z)$ be the inverse
Laurent series. It exists by formal inversion of $1/Z$ in $1/T$.
For $Q\in\C[T]\setminus\C[U]$ define $j_1(Q)>j_2(Q)>\cdots$
to be the decreasing list of integers $j\notin r\Z$ for which
$[Z^j]Q(T(Z))\ne0$. The same notation for $Q=T$ refers to the
inverse series itself. Set
\[
 \calS_Q=\{k\in\Z_{\ge0}:j_{k+1}(Q)=1-kr\}.
\]
Call $k\in\calS_Q$ a \emph{hit} and a positive member of $\calS_T$
a \emph{return}. Periodicity below refers to the positions of nonzero
coefficients. The coefficient values need not repeat.

\begin{theorem}\label{law}
The list is infinite. For every integer $k\ge0$ we have the sharp bound
\begin{equation}\label{bound}
 j_{k+1}(Q)\ge1-kr .
\end{equation}
If $k\in\calS_Q$, then
\begin{equation}\label{reset}
 j_{k+i}(Q)+kr=j_i(T)\qquad(i\ge1).
\end{equation}
Either $\calS_T=\{0\}$ or $\calS_T=h\Z_{\ge0}$ for some $h\ge1$.
If $\calS_Q$ is nonempty then
$\calS_Q=\min(\calS_Q)+\calS_T$.
Consequently, if $\calS_Q$ contains two distinct indices, the support
of $Q(T(Z))$ is, up to finitely many terms, a union of $h$ distinct
progressions of step $-rh$. Its least eventual period towards negative exponents
is $rh$. In particular
\[
 \lim_{N\to\infty}
 \frac{\#\{1\le m\le N:[Z^{-m}]Q(T(Z))\ne0\}}{N}=\frac1r
\]
in this case.
\end{theorem}

\begin{proof}
For $i\ge1$ a polynomial in $T$ has no nonzero coefficient at
$-ir$. Indeed, $Q\,d(U^i)$ is the differential of a polynomial.
Its coefficient at $Z^{-1}dZ$ is $ir[Z^{-ir}]Q$ and is zero.

The polynomial $X^r-U(T)$ is irreducible over $\C(T)$.
A monic factor of degree $0<b<r$ would have constant coefficient
a nonzero constant times $Z^b$, since the roots are $\omega Z$
with $\omega^r=1$. If $Z^b$ were rational, its $r$th power
would give $r\mid b\,\ord_\alpha U$ at each finite root $\alpha$.
The gcd assumption gives $r\mid b$. Hence $1,Z,\ldots,Z^{r-1}$
are independent over $\C(T)$. If the list were finite, so would
be the full Laurent expansion by the preceding residue argument.
Group it as $\sum_{i=0}^{r-1}Z^i R_i(U)$ with Laurent
polynomials $R_i$. Independence kills all terms except $R_0$,
which is polynomial by the first paragraph. Thus the list is
infinite for $Q\notin\C[U]$.

For any integer $b\notin r\Z$ and polynomial $F$ define
\[
 \mathcal L_b F=UF-(1+b/r)\int F\,dU .
\]
The integration constant is immaterial modulo $\C[U]$.
No logarithmic term occurs, since $[Z^{-r}]F=0$.
Away from multiples of $r$, the map moves the term at $j$ to $j+r$
with multiplier
\begin{equation}\label{shift}
 \frac{j-b}{j+r}.
\end{equation}
It kills exactly one such exponent when $b$ occurs. It preserves
$\C[U]$. Begin with $F_0=Q$ and successively set
$F_{k+1}=\mathcal L_{j_1(F_k)}F_k$. Then
$j_i(F_k)=j_{k+i}(Q)+kr$ for every $i\ge1$.
After removing all terms with exponents in $r\Z_{\ge0}$, which
amounts to subtracting a polynomial in $U$, the remaining
polynomial is nonzero and has degree $j_1(F_k)\ge1$.
This proves \eqref{bound}. For $Q=T$ and $U=T^r+1$ the expansion
$T(Z)=Z(1-Z^{-r})^{1/r}$ attains it for every $k$ simultaneously. Equality means precisely
$F_k=cT+H(U)$ with $c\ne0$. Its list is that of $T$,
proving \eqref{reset}.

In particular $k\in\calS_Q$ implies
$k+n\in\calS_Q$ if and only if $n\in\calS_T$, for every $n\ge0$.
Now $0\in\calS_T$. If this set has a least positive element $h$,
division with remainder gives $\calS_T=h\Z_{\ge0}$.
The assertion about $\calS_Q$ follows. When such an $h$ exists,
$j_{i+h}(T)=j_i(T)-hr$ gives exactly $h$ progressions, since
$1=j_1(T)>\cdots>j_h(T)>1-hr$. Relation \eqref{reset} transfers
them to the tail for $Q$. Their total density is $h/(hr)$.

To check minimality, an eventual period $p>0$ in the exponents
would give $q=p/r$ occupied positions per period by the density
just computed. In particular $q$ is an integer. By \eqref{reset},
$j_{i+q}(T)=j_i(T)-p$ for all large $i$. Take $i=1+nh$ and
cancel the $n$ known shifts by $hr$. This gives
$j_{q+1}(T)=1-qr$, so $h\mid q$.
\end{proof}

\paragraph{A bound without any equality assumption.}
Let $N\ge0$ be an integer and $b$ the number of strictly positive exponents in the list
for $Q$. By \eqref{bound} the number of nonzero negative coefficients
down to and including $-N$ is at least
\[
 \max\bigl\{0,\ 1+\lfloor(N+1)/r\rfloor-b\bigr\}.
\]
In particular the lower density is at least $1/r$.
The converse from this density to a hit fails for general $Q$.
For $U=T^r+1$ and $Q=T^{r+1}$ the expansion
\[
 Z^{r+1}(1-Z^{-r})^{1+1/r}
\]
has all its binomial coefficients nonzero. Thus $j_{k+1}=r+1-kr$
and $\calS_Q$ is empty despite density $1/r$.

\paragraph{Related bounds.}
Dutter~\cite[Theorem~2.1]{Dutter} bounds the positions of nonzero
Taylor coefficients using the poles of a function and the ramification
of the local coordinate on a curve. Here subtract the terms of
exponent in $r\Z$ from $Q(T(Z))$, leaving a polynomial $\widetilde Q$
in $T$. For $x=1/Z$ and $b_0=j_1(Q)$ the Taylor exponents of
$x^{b_0}\widetilde Q(T)$ are $b_0-j_{k+1}(Q)$, bounded above by
$b_0-1+kr$ by \eqref{bound}. Puiseux expansions of polynomial
composites with inverse branches also occur in the polynomial moment
problem~\cite[Section~4.2]{PM}.

A general density statement follows from Bell, Chen and
Hossain~\cite[Theorem~1.4]{BCH}. The Taylor series above is algebraic,
hence D-finite since its derivatives lie in a finite extension of
$\C(x)$. Its coefficients lie in the characteristic-zero field
generated over $\mathbb Q$ by the finitely many coefficients of $U$
and $Q$. For the trivial multiplicative group $G=\{1\}$, the cited
theorem applies to membership both in $G\cup\{0\}$ and in $G$.
Each index set agrees with an eventually periodic set outside a
set of upper Banach density zero. Their difference is the zero set,
with exceptional set contained in the union of the two exceptional
sets. Taking the complement and undoing the finite shift shows that
the support has a rational natural density. Theorem~\ref{law} gives the exact eventual period
when there are two hits.

\section{Consequences at critical points}
\begin{proposition}\label{crit}
If $k\in\calS_Q$, there is a constant $c=c_{Q,k}\ne0$ such that
\[
 U^k Q'\equiv c\pmod{U'} .
\]
If $k>0$ this requires $U$ to be squarefree. Suppose
$h\in\calS_T$ is positive and put $\lambda_i=j_i(T)$,
$1\le i\le h$. All finite critical values $v$ satisfy $v^h=c_{T,h}$.
All finite critical points have the same ramification index $e_0\ge2$, given by
\begin{equation}\label{ram}
 \frac1{e_0}=\frac{h-1}{2}+\frac{\lambda_1+\cdots+\lambda_h}{rh}.
\end{equation}
Here ramification index means the order of $U(T)-U(\alpha)$
at the critical point $\alpha$. If $e_0>2$, then
$U=(T-\alpha)^r+\gamma$ for some $\alpha\in\C$, $\gamma\ne0$.
\end{proposition}

\begin{proof}
Differentiation with respect to $T$ gives
$(\mathcal L_b F)'=UF'-(b/r)U'F$.
Iterating modulo $U'$ and using $F_k=cT+H(U)$ proves the congruence.
In particular $U$ and $U'$ have no common root when $k>0$.
For $Q=T$ and $k=h$ this gives $v^h=c_{T,h}$. Write $c=c_{T,h}$
for the rest of this proof.

Write $t=U(T)=Z^r$, $\beta=[Z^0]T(Z)$ and $f=T-\beta$.
The series for $f$ has no exponents in $r\Z$ by the residue argument
and its leading degree. Work in $\C(T)$ with
$D=d/dt=(U')^{-1}d/dT$ and $\Theta=tD$.
Applying $h$ successive eliminations to $f$ gives $cf+H_1(t)$.
Indeed subtracting $\beta$ only changes the result by a polynomial
in $t$. The $i$th index removed is $b_i=\lambda_i+(i-1)r$.
Since
\[
 D\mathcal L_b F=(\Theta-b/r)F,\qquad
 D^{i-1}\Theta=(\Theta+i-1)D^{i-1},
\]
we have $D^i\mathcal L_{b_i}F=(\Theta-\lambda_i/r)D^{i-1}F$.
Applying this identity successively yields
\begin{equation}\label{ode}
 cD^h f=\prod_{i=1}^h(\Theta-\lambda_i/r)\,f .
\end{equation}
Indeed $D^hH_1$ contributes only integer powers of $t$, whereas
the other expressions have only noninteger powers, so $D^hH_1=0$.
Equality of the expansions at infinity gives an identity in $\C(T)$,
valid on every local inverse branch.

The two highest derivative terms after moving the left side
to the right are
\[
 (t^h-c)D^h f
  +\left(\binom h2-\sum_i\lambda_i/r\right)t^{h-1}D^{h-1} f.
\]
For $h=1$ this is the entire equation. Put $s=t-v$ at the value
$v=U(\alpha)$ of a critical point and write the local inverse as
\[
 f=\alpha-\beta+a_1s^\delta+a_2s^{2\delta}+\cdots,\qquad
 \delta=1/e_\alpha,\quad a_1\ne0.
\]
One obtains the expansion by taking an $e_\alpha$th root of $U-v$
locally and reverting a series with nonzero linear coefficient.
Since $v\ne0$ and $v^h=c$, the coefficient of $D^h$ vanishes simply.
The operator $\prod_i(\Theta-\lambda_i/r)-cD^h$ therefore lowers
exponents by at most $h-1$. On $s^q$ the coefficient at $s^{q-h+1}$ is
\[
 I(q)=v^{h-1}\prod_{j=0}^{h-2}(q-j)
 \left[h(q-h+1)+\binom h2-\frac1r\sum_i\lambda_i\right]
\]
with an empty product for $h=1$. For a term of the inverse with $0<q<1$, no other term
can contribute at this exponent. Lower powers
have a different fractional part, and higher powers cannot drop
far enough. Hence $a_1 I(\delta)=0$. The prefactor
is nonzero for $0<q<1$, so solving the linear equation in brackets
gives \eqref{ram} independently of $\alpha$.

Now suppose $e=e_0>2$. Then $2\delta\in(0,1)$ and $I(2\delta)\ne0$,
so $a_2=0$ at every critical point. Write
$U(\alpha+x)-v=A x^e+B x^{e+1}+O(x^{e+2})$.
Substitution at $s^{1+\delta}$ gives
$eA a_1^{e-1}a_2+B a_1^{e+1}=0$, hence $B=0$.
Let $R$ be the monic polynomial having a simple zero at each distinct
critical point and no other zeros. Then $U'=rR^{e-1}$, and the
coefficient of $x^e$ in $U'(\alpha+x)$ gives
\[
 0=(e+1)B=\frac{r(e-1)}2 R'(\alpha)^{e-2} R''(\alpha).
\]
Thus $R$ divides $R''$, forcing $R''=0$. Since $R$ is nonconstant,
it is linear. Integration gives $U=(T-\alpha)^r+v$, as asserted.
\end{proof}

\paragraph{A limitation of the critical-value test.}
Take $U=T^5-\tfrac{10}3 T^3+5T$. The polynomial
$\tfrac3{16}(U+8/3)$ occurs in Bauer, Catanese and
Grunewald~\cite[Proposition~4.3(ii)]{BCG}. Here $U'=5(T^2-1)^2$ and
$U(\pm1)=\pm8/3$. Thus $U^2\equiv64/9\bmod U'$ and both critical
points have index three. There is no return by Proposition~\ref{crit},
since this polynomial has two distinct critical points.

\section{Least return time one or two}

Write $\mathcal T_r$ for the Chebyshev polynomial specified by
$\mathcal T_r((w+w^{-1})/2)=(w^r+w^{-r})/2$.

\begin{theorem}\label{classify}
Under the normalization of Section~1 the following hold.
\begin{enumerate}
\item The least positive element of $\calS_T$ is one exactly when
\[
 U(T)=(T-\beta)^r+\gamma,\qquad \gamma\ne0 .
\]
\item The least positive element is two exactly when $r\ge3$ and
\[
 U(T)=A\,\mathcal T_r(BT+C),\qquad AB\ne0
\]
with monic leading term. In this case the two finite critical
values are opposite. No additive shift of the range is allowed
in this formula.
\end{enumerate}
\end{theorem}

\begin{proof}
For a return at one, Proposition~\ref{crit} gives just one critical value $\gamma\ne0$.
If $U-\gamma$ has $s$ distinct roots then their contribution to the
degree of $U'$ is $r-s$. This must be $r-1$, hence $s=1$.
Conversely the displayed form gives
$T=\beta+Z(1-\gamma Z^{-r})^{1/r}$. Its nonconstant exponents
are all $1-kr$, $k\ge0$, with nonzero coefficients.

Suppose the least positive return is two. The finite critical values
belong to $\{v,-v\}$ for $v^2=c_{T,2}\ne0$. A single value would
give the previous case, so both occur and $r\ge3$.
Proposition~\ref{crit} now forces all finite critical points to be
simple zeros of $U'$. This is the classical Chebyshev criterion
after rescaling the range~\cite[Theorem~4.1]{BCG}.
We give a direct proof to keep track of the normalization.

Each of the $r-1$ critical points is a double zero of $U^2-v^2$.
There are exactly two remaining simple zeros $u_1\ne u_2$,
since any further multiple zero would be critical. Comparing leading terms gives
\[
 r^2(U^2-v^2)=(T-u_1)(T-u_2)(U')^2.
\]
Set $x=(2T-u_1-u_2)/(u_2-u_1)$ and $P(x)=U(T)/v$.
Then $(x^2-1)(P')^2=r^2(P^2-1)$. Differentiate and cancel $2P'$ to get
\[
 (x^2-1)P''+xP'-r^2 P=0 .
\]
The defining Laurent identity for $\mathcal T_r$ gives this
equation by differentiation. Polynomial solutions of degree $r$
are unique up to scaling since the leading term in degree $j<r$
has multiplier $j^2-r^2\ne0$. As $P(1)=\pm1$ we get
$P=\pm\mathcal T_r$.

Conversely let $U=A\mathcal T_r(BT+C)$ be monic, $r\ge3$.
Take the square root below with leading term $Z^r/A$ and choose
\[
 W=\left(\frac{Z^r}A+\sqrt{\frac{Z^{2r}}{A^2}-1}\right)^{1/r}
   =2B Z\left(1-\frac{A^2}{4r}Z^{-2r}+O(Z^{-4r})\right),
\]
where $A\,2^{r-1}B^r=1$. Then
$T=-C/B+(W+W^{-1})/(2B)$. The first three exponents outside
$r\Z$ are $1,-1,1-2r$, with coefficients $1,1/(4B^2),-A^2/(4r)$,
respectively.
Since $-1>1-r$, the least positive return is two. Adding a nonzero
constant to $U$ would shift the two critical values away from
a pair with sum zero.
\end{proof}

\section{Every positive integer occurs as a least return time}
\begin{proposition}\label{cycle}
Let $U=T^r+aT$ with $a\in\C^\times$, and set $h=r-1$.
For $1\le q\le h$ and $k\ge0$,
\[
 j_{k+1}(T^q)=1+((q-1+k)\bmod h)-kr,\qquad
 \calS_{T^q}=\{k\in\Z_{\ge0}:k+q\equiv1\pmod h\},
\]
where the remainder belongs to $\{0,\ldots,h-1\}$.
In particular the least return of the inverse is $r-1$.
\end{proposition}
\begin{proof}
The roots of $U$ are simple. Work in the vector space
$\C[T]/\C[U]$, writing $[F]$ for a class.
Each elimination operator induces a linear map on this space.
Since $j_1(T^q)=q$, direct integration gives
\[
 [\mathcal L_q T^q]=\frac{a q(r-1)}{r(q+1)}[T^{q+1}].
\]
For $q=h$ the last class is $[T^r]=-a[T]$.
Thus at every step the next polynomial is, modulo $\C[U]$, a
nonzero multiple of the next monomial in the cycle
$T,T^2,\ldots,T^h,T$. This includes the one-term cycle for $r=2$.
Starting with $T^q$ gives $j_1(F_k)=1+((q-1+k)\bmod h)$.
The identity $j_1(F_k)=j_{k+1}(T^q)+kr$ proves both formulas.
\end{proof}

\section{Counting critical values and testing for a return}
\label{sec:count}
\begin{theorem}\label{count}
Let $s$ be the number of distinct finite critical values of $U$.
If the inverse has a positive return, its least positive return is $s$.
In particular $s\le r-1$, and a positive return exists exactly when
\[
                       j_{s+1}(T)=1-rs .
\]
\end{theorem}

\begin{proof}
Let $h$ be the least positive return. The case $s=1$ follows
from Theorem~\ref{classify}, since the unique critical value is
nonzero by Proposition~\ref{crit} and the fibre count at the start
of the proof of Theorem~\ref{classify} gives the power case.
Suppose $s>1$. By Proposition~\ref{crit}
the $r-1$ finite critical points are simple zeros of $U'$.
The set $V$ of their values lies in $\{v:v^h=c\}$ for a fixed
$c\ne0$. In particular $s\le h$.

Use centered coordinates $P(z)=U(z+\beta)$ with
$\beta=[Z^0]T(Z)$. Comparing the coefficients of $Z^{r-1}$ in
$U(T(Z))=Z^r$ gives $[z^{r-1}]P=0$. Thus the $r$ branches $z_i$
of $P(z_i)=t$ sum to zero. They all satisfy \eqref{ode}.
Work with their complex span $E$ as analytic germs at a common
regular base point $t_*$ of sufficiently large modulus. All inverse
expansions converge by local analytic inversion, using a square root
at a simple critical point and inverting $1/Z$ in $1/T$ at infinity.

\paragraph{One line of differences per value.}
Near a critical value $v$, the difference of the two branches at
each critical point over $v$ is a series in odd powers of
$(t-v)^{1/2}$ with nonzero first coefficient. All these differences
are proportional. Indeed, cancel the first terms of two such
solutions of \eqref{ode}. If a nonzero remainder began at a
half-integer $q\ge3/2$, the coefficient at exponent $q-h+1$
would be its leading coefficient times $I(q)$ from the proof
of Proposition~\ref{crit}. The only nonintegral root of $I$ is
$1/2$ by \eqref{ram}. This is a contradiction. The same argument
works for any two such differences solving the same equation
near $v$, even if they come from different inverse functions.

Choose a generating system of loops around the $s$ punctures of
$\C\setminus V$, each based by a path to a small circle. One may
obtain these generators by cutting along disjoint arcs from the
punctures to infinity. The resulting permutations $\sigma_v$ are
products of disjoint transpositions, one for each critical point
over $v$. We use the same symbol for a loop's action on the germs.
The group $G$ they generate is transitive because the preimage of the
punctured plane under $P$ is the plane minus a finite set, and
a path upstairs joining two points in one fibre projects to a loop.
It follows that the graph of all the transpositions is connected.
There are exactly $r-1$ transpositions in total, counted with
multiplicity. We do not assume that individual transpositions
in these products belong to $G$. On the generators $z_i$ of $E$, the map
$\sigma_v-1$ gives precisely the edge differences over $v$, up to
sign, and zero on fixed branches. Its image is the one line proved
above, transported to the base point. By connectivity, sums along
paths give all differences $z_i-z_j$. Since
$z_i=r^{-1}\sum_j(z_i-z_j)$, we have
\begin{equation}\label{edge-span}
             E=\sum_{v\in V}(\sigma_v-1)E,\qquad \dim E\le s .
\end{equation}

\paragraph{A common projection at infinity.}
Here is a direct way to compare two branch spans. For $v,w\in V$
put $\rho=w/v$, so $\rho^h=1$. Alongside $E$ take the span
$E_\rho$ of the branches of $P(y)=\rho t$. These rotated branches
also satisfy \eqref{ode}, since $\Theta$ commutes with rotation
and $D^h$ acquires the factor $\rho^h$. Both collections have a
colliding pair above $t=v$. On a common slit disc the two pair
differences are proportional by the indicial calculation. Continue
this identity along one path in
$\Omega=\C\setminus(V\cup\rho^{-1}V)$ to $t_*$. We continue the
algebraic inverse branches, which are unramified on $\Omega$ even
at any further zeros of $t^h-c$. Continuation along the reverse
path is its inverse. Thus a nonzero difference of two branches of
$P(z)=t$ lies in $E\cap E_\rho$. Both spans, and hence their
intersection, are stable under every loop in $\Omega$. All linear
combinations of germs here have constant complex coefficients.

Choose a local determination $Z=t^{1/r}$ at this point and put
$f(Z)=T(Z)-\beta$. Write $\mu_k$ for the group of $k$th roots of
unity. The branches of $P(z)=t$ are $z_\omega=f(\omega Z)$,
$\omega\in\mu_r$. After lifting to the $Z$-plane, the finitely
many series for these and the rotated branches converge on a
common exterior domain $|Z|>R_0$. An equality of germs at the chosen
lift of $t_*$ holds on that domain by the identity theorem, so
their Laurent coefficients may be compared.

Continuation $M$ along the positively oriented
circle of radius $|t_*|$ sends $z_\omega$ to $z_{\zeta\omega}$,
where $\zeta=\exp(2\pi i/r)$. This circle lies in $\Omega$. Hence
the projection onto Laurent powers congruent to $1$ modulo $r$,
\[
  \Pi_1=\frac1r\sum_{m=0}^{r-1}\zeta^{-m}M^m,\qquad
  \Pi_1 z_\omega=\omega g,\qquad
  g=\frac1r\sum_{\nu\in\mu_r}\nu^{-1}z_\nu ,
\]
preserves the intersection. The common difference projects to
$(\omega_1-\omega_2)g$ for distinct labels $\omega_1,\omega_2$.
As $[Z]g=1$, this gives $0\ne g\in E\cap E_\rho$.

For any loop in $\Omega$ inducing the permutation $\pi$ of the
labels, compare the convergent expansions in the original choice
of $Z$ at $t_*$. The continued germ $\pi g$ satisfies
\[
 [Z](\pi g)=\frac1r\sum_{\nu\in\mu_r}\frac{\pi(\nu)}{\nu},
 \qquad
 1-\Re\bigl([Z](\pi g)\bigr)
     =\frac1{2r}\sum_{\nu\in\mu_r}|\pi(\nu)-\nu|^2 .
\]
Thus every nonidentity permutation moves $g$. If
$v'\in V\setminus\rho^{-1}V$, join $t_*$ in $\Omega$ to a small
circle enclosing only $v'$ among the two sets of punctures, traverse
the circle once and return along the same path. This loop acts
nontrivially on the original branches and fixes every rotated
branch, contradicting $g\in E_\rho$. We obtain
$V\subseteq\rho^{-1}V$, hence equality by cardinality.

Now the same generating loops can be used for both collections.
For each $v'\in V$ the nonzero difference $\sigma_{v'}g-g$
generates the one-dimensional image of $\sigma_{v'}-1$ on $E$.
These differences lie in $E_\rho$, so \eqref{edge-span} gives
$E\subseteq E_\rho$. Continuation from $t_*$ to $\rho t_*$
identifies the original branch spaces at these two regular points.
Precomposition with $t\mapsto\rho t$ then carries the latter space
isomorphically onto $E_\rho$. Thus $E=E_\rho$.

Fix $v_0\in V$. Every $w/v_0$ with $w\in V$ preserves $V$, and
every rotation preserving $V$ is determined by its image of $v_0$.
The group of these rotations therefore has order $s$ and lies in
$\mu_h$. In particular $s\mid h$, and we have proved
\begin{equation}\label{rotation}
                  V=v_0\mu_s,\qquad E_\rho=E\quad(\rho\in\mu_s).
\end{equation}

\paragraph{Counting exponents.}
Return to infinity and write $f(Z)=T(Z)-\beta$, $t=Z^r$.
The branches are $f(\omega Z)$, $\omega^r=1$. To count the occupied
classes modulo $r$, observe that $\dim E$ equals their number.
Indeed, averaging $\omega^{-a}f(\omega Z)$ over $\omega^r=1$ extracts
a series $f_a$ containing exactly the terms in class $a$.
Conversely $f(\omega Z)=\sum_{a=0}^{r-1}\omega^a f_a(Z)$, and the
nonzero $f_a$ have disjoint supports. For a primitive $rs$th root $\xi$, the series $f(\xi Z)$
solves $P(f(\xi Z))=\xi^r t$. Since $\xi^r\in\mu_s$,
\eqref{rotation} gives $f(\xi Z)=\sum_{\omega\in\mu_r}d_\omega
f(\omega Z)$ with $d_\omega\in\C$. At any occupied exponent $j$,
coefficient comparison gives $\xi^j=\sum_\omega d_\omega\omega^j$.
The right side depends only on $j\bmod r$. Thus each occupied
class modulo $r$ is confined to one class modulo $rs$.

The interval $(1-rh,1]$ contains exactly $h$ exponents of $f$,
by the return at $h$ and the absence of powers in $r\Z$. At most
$s$ residue classes modulo $rs$ occur, each with room for exactly
$h/s$ integers in this interval. Consequently $h\le(\dim E)h/s\le h$, so
$\dim E=s$ and all these places are occupied. If $h>s$, then
$(1-rs,1]$ has $s$ exponents and $1-rs$ itself is present, since
it is inside the longer interval and congruent to $1$ modulo $rs$.
This would give a return at $s$, contradicting minimality.
Hence $h=s$.
\end{proof}

\paragraph{Finite test.}
One can obtain $s$ as the degree of the squarefree part in $t$ of
$\operatorname{Res}_z(U'(z),U(z)-t)$, since its roots are precisely
the finite critical values. Expand $T(Z)$ down to $Z^{1-rs}$ and
test for a nonzero coefficient there and exactly $s$ larger
exponents outside $r\Z$. The test reaches negative powers
down to $Z^{-(rs-1)}$, with $rs-1\le r(r-1)-1$. Equivalently,
for $y=uT(1/u)$ compute through $u^{rs}$ inclusive. This is a
finite algebraic criterion over $\C$ and an algorithm whenever
field operations and equality tests are effective on the input
coefficients. The number of critical values alone does not assert
existence, as the degree-five example in Section~2 shows.

Even simplicity and a regular polygon of critical values do not
suffice. For $U=T^4+3T^2+T+3/2$ the discriminant of $U-t$ is
$729-256t^3$, so $s=3$ and all three critical points are simple.
The inverse starts with
\[
     Z-\frac34 Z^{-1}-\frac14 Z^{-2}-\frac3{32}Z^{-3}+O(Z^{-4}).
\]
These coefficients follow by cancelling the powers $Z^2,Z,1$
in $U(T(Z))-Z^4$. Thus $j_4=-3$ instead of $-11$, ruling out
a positive return by Theorem~\ref{count}. In fact the target term
itself is present. For $y=uT(1/u)$, the identity
$y^4+3u^2 y^2+u^3y+3u^4/2=1$ determines successive coefficients
of $y$ with multiplier $4$. It gives
$[Z^{-11}]T(Z)=[u^{12}]y=-6391/65536$. Counting the preceding
terms in the test is essential.

\section{Distinct critical values}\label{sec:distinct}

The preceding results also give a converse to the monomial cycle
for a class of polynomial maps. Throughout this section $r\ge3$.

\begin{theorem}\label{distinct}
Assume that $U$ takes distinct values at distinct finite critical
points. The inverse has a positive return if and only if
\[
 U(T)=(T-\beta)^r+\gamma\quad(\gamma\ne0)
 \qquad\text{or}\qquad
 U(T)=(T-\beta)^r+a(T-\beta)\quad(a\ne0).
\]
The respective least return times are $1$ and $r-1$.
\end{theorem}

\begin{proof}
Translation in $T$ changes the inverse only by a constant. The
converse follows from Theorem~\ref{classify} and
Proposition~\ref{cycle}. For the second form the critical points
satisfy $(T-\beta)^{r-1}=-a/r$ and their values are
$a(1-1/r)(T-\beta)$, so the stated hypothesis holds.

Suppose there is a positive return. A single critical value gives
the power case. Otherwise Proposition~\ref{crit} gives simple
critical points and the hypothesis gives $s=r-1$. Use the
notation of Theorem~\ref{count}. All nonidentity generators around
critical values are now individual transpositions. The connected
graph argument gives the full symmetric group, since swaps along
a path generate the swap of its endpoints.

For any $v,w\in V$ fix $\rho=w/v$. By \eqref{rotation} the branches
$z_i$ of $P(z)=t$ and $y_i$ of $P(y)=\rho t$ have the same branch
locus in the finite plane and span the same space of germs. The only constant linear
relations among the $z_i$ are multiples of $\sum_i z_i=0$.
Indeed a transposition applied to a relation and subtracted from
it gives $(a_i-a_j)(z_i-z_j)=0$ for the two corresponding
coefficients. Hence every $y_i$, in particular $y_1$, has a unique
representation
\[
                       y_1=\sum_{j=1}^r a_j z_j,\qquad \sum_j a_j=0.
\]
A loop in $\C\setminus V$ sending $z_j$ to $z_{\pi(j)}$ carries
$y_1$ to a germ with normalized coefficients $(a_{\pi^{-1}(j)})_j$.
Every $\pi\in S_r$ occurs. By uniqueness, distinct tuples give
distinct germs. The orbit of $y_1$ has size $r$ by connectedness of
the rotated covering, so its tuple has exactly $r$ permutations.
No identification of the two actions on the branch labels is needed.

There must be one exceptional coefficient and $r-1$ equal ones.
Indeed a coefficient of multiplicity $k$ with $2\le k\le r-2$
would allow at least $\binom rk>r$ permutations. If all entries
are distinct there are $r!>r$, and if all coincide there is only
one. Thus centering gives $y_1=\lambda z_j$ for some $j$ with
$\lambda\ne0$. It follows that
$P(\lambda z)=\rho P(z)$ identically, since it holds on a
nonconstant branch. Taking $w\ne v$ forces $P(0)=0$.
Squarefreeness from Proposition~\ref{crit} gives $P'(0)\ne0$,
so $\lambda=\rho$ for each rotation. Monicity gives
$\rho^{r-1}=1$. For fixed $v$ the $r-1$ possible $w$ give all
$(r-1)$st roots of unity. Hence every exponent present in $P$ is
$1$ modulo $r-1$. This proves $P=z^r+az$ with $a\ne0$.
\end{proof}

\section{The complete list of positive returns}\label{sec:all}

The remaining issue is whether several simple critical points can
have the same value when the inverse returns and $s\ge3$.
We use the local permutations for a specific system of radial
loops based at the origin and carried into one another by rotation.
The shape of a transposition tree can depend on the choice of loops.
For a given pair of colours all nontrivial cycles of the product
for our loops have equal length.
Cycling the colours preserves this length, even though the rotation
need not permute the vertices.

\begin{lemma}\label{coloured-tree}
Let the edges of a finite tree have $s\ge3$ colours, each used
at least once. Assume that incident edges have different colours.
For each colour $a$, let $\sigma_a$
interchange the endpoints of every edge of that colour and fix all
other vertices. Suppose that
\begin{enumerate}
\item for each pair of different colours $a,b$, all nontrivial
cycles of $\sigma_a\sigma_b$ have the same length $m_{ab}$,
\item an $s$-cycle $\tau$ on the colours satisfies
$m_{\tau(a),\tau(b)}=m_{ab}$ for every pair.
\end{enumerate}
Then the tree is a star with one edge of each colour.
\end{lemma}

\begin{proof}
The subgraph formed by any two colours is a disjoint union of
alternating paths and isolated vertices. A path on $k\ge2$ vertices
gives one $k$-cycle of the product. Indeed, the product of the edge
transpositions of a tree in any order is a full cycle. To see this,
remove a leaf $x$ with neighbour $y$. Write the product as
$A(x\,y)B=(x\,A(y))AB$, where $A$ and $B$ fix $x$. By induction
$AB$ is a full cycle on the other vertices, and the extra
transposition inserts $x$ into that cycle. The case of one edge
starts the induction.

Join two colours when edges of those colours meet somewhere.
The resulting graph on the colours is connected, since the tree
is connected. Adjacency is equivalent to $m_{ab}\ge3$. Moreover,
if $a,b$ are adjacent then every edge of colour $a$ meets some edge
of colour $b$. Otherwise a single edge would be a component on two
vertices for this pair.

Take a longest path and let $u$ be its first vertex after its initial
leaf. All neighbours of $u$ except possibly the next vertex on the
path are leaves, since a longer initial segment would contradict
maximality. Let $a$ be the colour of the initial edge. Every neighbour
of $a$ in the graph on colours must occur at $u$, because the other
endpoint of this edge is a leaf. Thus these neighbouring colours
are pairwise adjacent. The same property holds at every colour by
the transitive symmetry $\tau$. A connected graph with this property
is complete, since a shortest path of length at least two could be
shortened at its first interior vertex.

It follows that $u$ is incident to all $s$ colours, at least $s-1$
of them leading to leaves. Any two of those leaf edges form a whole
two-colour component on three vertices. For any given pair of
colours, a power of $\tau$ takes both into the set of leaf colours
at $u$. At most two of the $s$ powers can hit an exceptional colour.
Thus every $m_{ab}=3$. If a neighbour of $u$ had a further edge,
its colour and the colour of the edge back to $u$ would form a path
of at least three edges, since both colours occur at $u$. This is
impossible. All neighbours of $u$ are leaves, as required.
\end{proof}

\begin{theorem}\label{no-repeats}
Under the hypotheses of Section~1, suppose that
the inverse has a positive return and that the number $s$ of
distinct finite critical values is at least three. Then $s=r-1$.
In particular distinct finite critical points have distinct values.
\end{theorem}

\begin{proof}
Use $P(z)=U(z+\beta)$ and the set $V$ of finite critical values.
By Proposition~\ref{crit} and \eqref{rotation}, all $r-1$ critical
points are simple, $V=v_0\mu_s$ for some $v_0\ne0$, and for a
primitive $s$th root $\rho$ the branches of $P(z)=t$ and $P(y)=\rho t$
span the same complex vector space of analytic germs at the large
regular base point. Both covers have the same finite branch locus
$V$. Continuing the two spaces along the same path to $0$ preserves
their equality. At $0$ write $E$ for this common space. The invertible
map $R\colon q(t)\mapsto q(\rho t)$ preserves $E$, since it takes
the first family of germs to the second.

For each $v\in V$ take a based loop $\gamma_v$ along the radius
from $0$ towards $v$, once positively round a small circle about
$v$, and back along the radius. Choose the same sufficiently small
radius for the circles, so they are disjoint and avoid the other
radial segments. These loops generate the fundamental group of
$\C\setminus V$. Indeed, cutting along the rays $\{av:a\ge1\}$
leaves a domain star-shaped about $0$. A loop transverse to these
rays splits, by paths back to $0$ in the cut domain, into loops
crossing just one ray once. Sliding that crossing towards the
corresponding endpoint gives $\gamma_v$ or its inverse.
Our choice of loops ensures $\gamma_{\rho v}=\rho\gamma_v$.
Let $S_v$ denote continuation on $E$ along $\gamma_v$. Uniqueness
of analytic continuation gives
\[
                        S_v R=R S_{\rho v}.
\]
This relation holds on the space of germs. It makes no assertion
that $R$ permutes the original branches.

Label the $r$ distinct germs of $P(z)=t$ at $0$. The permutation
$\sigma_v$ induced by $S_v$ is a product of disjoint transpositions,
one per critical point above $v$. Draw their edges with colour $v$.
The graph is connected by transitivity of the covering, since the
preimage of the punctured plane is a plane minus finitely many points.
There are $r-1$ edges counted with multiplicity, so the graph is a
tree. The colouring is proper. The action of the monodromy group
on $E$ is faithful because the distinct germs span $E$ and a
nonidentity permutation moves at least one of them.

The local difference calculation in Section~\ref{sec:count},
transported along these radii, gives
$\operatorname{rank}(S_v-I)=1$ for every $v$. Indeed all differences
from the colliding pairs over $v$ are proportional, and any such
difference is nonzero. Each $S_v$ is an involution and has determinant
$-1$. For $v\ne w$, put $D=S_v S_w$. Since
$D-I=S_v(S_w-I)+(S_v-I)$, we have
\[
   \operatorname{rank}(D-I)\le2,\qquad \det D=1 .
\]
The operator $D$ has finite order, so is diagonalizable over $\C$.
It is nonidentity since the two permutations use distinct nonempty
sets of tree edges. Consequently its two eigenvalues different from
$1$, counted with multiplicity, are $\lambda,\lambda^{-1}$ for a
root of unity $\lambda\ne1$. Both have order $m=\operatorname{ord}D$,
including the case $\lambda=-1$. A vector moved by $D$ has a
nonzero component in at least one of these eigenspaces, so its
orbit has length $m$. In particular every nontrivial cycle on
the original branch germs has this length. Conjugation by $R$ gives
$m_{\rho v,\rho w}=m_{v,w}$. Both hypotheses of Lemma~\ref{coloured-tree} hold.
The tree has exactly $s$ edges, whence $r-1=s$.
\end{proof}

\begin{corollary}\label{full-list}
Under the normalization of Section~1 a positive return of the
inverse occurs exactly for the union of the following families,
with monic leading term in each case.
\begin{enumerate}
\item $(T-b)^r+c$, $c\ne0$, of least return time one.
\item $A\mathcal T_r(BT+C)$, $AB\ne0$, $r\ge3$, of least return
time two.
\item $(T-b)^r+a(T-b)$, $a\ne0$, $r\ge4$, of least return time $r-1$.
\end{enumerate}
\end{corollary}
\begin{proof}
For $s=1,2$ apply Theorems~\ref{count} and~\ref{classify}.
For $s\ge3$ we have $r=s+1\ge4$ by Theorem~\ref{no-repeats}.
Theorem~\ref{distinct} applies, and its power case is excluded.
Conversely the return times follow from Theorem~\ref{classify}
and Proposition~\ref{cycle}. Translation of the variable changes
the inverse only by a constant. In degree three the last formula
would have least time two and is already covered by the second
family.
\end{proof}

\section{A hit at step one and a rational map}
There is a concrete interpretation of a hit at $k=1$. Write
$b=j_1(Q)>0$ and first subtract powers of $U$ from $Q$ so that
$\deg Q=b$. In particular $r\nmid b$.

\begin{proposition}\label{map}
We have $1\in\calS_Q$ if and only if there exists a unique
$Q_0\in Q+\C[U]$ of degree $b$ satisfying
\begin{equation}\label{w}
 U Q_0'-(b/r)U' Q_0=c,\qquad c\in\C^\times .
\end{equation}
Equivalently, the coset contains a degree-$b$ representative $Q_0$
for which the rational function
\[
 H(T)=\frac{Q_0(T)^r}{\lc(Q_0)^r U(T)^b}
\]
has ramification index $b+r-1$ at infinity.
For this representative the only possible critical values of $H$
are $0,1,\infty$.
\end{proposition}
\begin{proof}
A hit gives $\mathcal L_b Q=cT+G(U)$ and hence the left side
of \eqref{w} for $Q$ equals $c+U'G'(U)$. Replacing $Q$ by
$Q+S(U)$ changes the result by
$U'(tS'(t)-(b/r)S(t))$ at $t=U$. The map on $S$ is invertible
on polynomials, with multipliers $m-b/r$ in degree $m$.
Moreover the left side for $Q$ has degree less than $b+r-1$
by cancellation of the leading terms. Thus $\deg G'(U)<b$
if $G'\ne0$. Solving $tS'-(b/r)S=-G'$ gives a correction $S(U)$
of degree less than $b$. If two representatives satisfy \eqref{w},
the difference of their right sides is divisible by the nonconstant
$U'$. It must be zero, so invertibility gives the same representative.
Conversely \eqref{w} makes $\mathcal L_b Q_0$ linear with
nonzero slope. The support outside $r\Z$ is unaffected by the
change of representative, proving the equivalence.

For any representative of degree $b$, let $W$ denote the left
side of \eqref{w}. It cannot vanish identically, since then
$H$ would be constant and $Q_0^r$ would be proportional to
$U^b$, contradicting the gcd condition and $r\nmid b$.
Direct differentiation gives
\[
 H'=\frac{r Q_0^{r-1} W}{\lc(Q_0)^r U^{b+1}} .
\]
Since $H(\infty)=1$, the leading nonconstant term $aT^{-m}$ of
$H$ contributes $-maT^{-m-1}$ to $H'$. Thus
\[
 e_\infty(H)=\ord_\infty(H-1)=\ord_\infty H'-1
            =b+r-1-\deg W.
\]
Here $\ord_\infty(A/B)=\deg B-\deg A$. Thus the stated index
occurs precisely for a nonzero constant $W$.
In this case $U,Q_0$ have no common root or multiple root, as either
would force $W$ to vanish there. Away from their zeros and infinity
the derivative cannot vanish. This proves the final assertion.
\end{proof}

\paragraph{Degree of the difference.}
For the selected representative put $A=(Q_0/\lc(Q_0))^r$ and
$B=U^b$. They are coprime of degree $br$, with $b$ and $r$ distinct
roots respectively. Since $H-1=(A-B)/B$, the hit gives
\[
 \deg(A-B)=br-(b+r-1)=(b-1)(r-1).
\]
This is the Davenport--Zannier equality for these multiplicities
\cite[Definition~1.1 and Corollary~2.3]{PZ}. The usual normalization
$A/(A-B)$ differs from $H$ by the target transformation $z/(z-1)$.

For $U=T^r+aT$ with $a\ne0$ and $Q=T^{r-1}$,
Proposition~\ref{cycle} gives
a hit at step one. Substitution into \eqref{w} gives
$Q_0=T^{r-1}+a(r-1)/r$ and $c=-(a(r-1)/r)^2$.
For instance $U=T^3-3T=2\mathcal T_3(T/2)$ gives $Q_0=T^2-2$,
$c=-4$ and $\calS_{Q_0}=1+2\Z_{\ge0}$. The normalized map
$(T^2-2)^3/(T^3-3T)^2$ has index four at infinity.

The choice of representative matters. For $U=T^2+1$ and $Q=T+1$,
$Q_0=T$ works. Using $Q$ instead gives $W=1-T$ and a critical value
$2$ at $T=1$. Conversely, the restriction on critical values alone
cannot guarantee a hit. For $U=T^r+1$, $Q=T^{r+1}$, the function
$(T^r/(T^r+1))^{r+1}$ branches only over $0,1,\infty$, but its index
at infinity is $r$ instead of $2r$. The binomial expansion in
Section~1 rules out all hits.

\paragraph{Scope.}
Corollary~\ref{full-list} concerns positive returns of the inverse.
By Theorem~\ref{law}, two hits for any $Q$ force $U$ into this
list. A single positive hit need not do so. For example, take
\[
 U=T^5+15T^3+15T^2+45T+90,\qquad Q=T^3+9T+9 .
\]
Direct expansion gives $5UQ'-3U'Q=2835$, which also implies that
$U$ is squarefree. Proposition~\ref{map} gives a hit at step one.
The vanishing fourth-degree coefficient means that $U$ is already
centred. In degree five every centred member of the three families
has zero quadratic coefficient. Thus this $U$ admits no positive
return, and Theorem~\ref{law} gives $\calS_Q=\{1\}$.

\section*{AI-use disclosure}
This manuscript was primarily generated with the assistance of AI. Independent human verification is not claimed.

\end{document}